\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={A symmetric octagon above the hexagonal quadrilateral threshold},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Cstar}{3+2\sqrt2}

\PaperTitle{A symmetric octagon above the hexagonal quadrilateral threshold}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{31 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For an origin-symmetric planar convex body \(K\), let \(W(K)\) be the least
sum of its four vertex gauges among origin-centered quadrilaterals containing
\(K\). We exhibit the rational octagon
\(K=\conv\{\pm(500,0),\pm(491,480),\pm(0,500),\pm(-480,40)\}\) and prove
\[
\frac{11657}{2000}\le W(K)\le\frac{12859729099}{2206320000}.
\]
The lower endpoint is greater than \(3+2\sqrt2\), the affine-regular hexagon
value. Thus that value is not a universal upper bound for centered
quadrilateral enclosures, even for symmetric octagons. The proof reduces all
supporting-strip directions to finitely many facet pairs and four one-variable
families, then verifies explicit rational quadratics. A second exact
implementation checks the complete two-normal parameter space. The result
does not decide the corresponding bound for the unrestricted vertex index.
\end{abstract}
\PaperAssuranceStatus{The counterexample is a provisional candidate,
supported by a written proof, exact rational checks and substantive adversarial
AI correctness review and a fresh-context exposition audit. No qualified
human mathematical examination or proof-assistant verification is documented. Full verification
of the general geometric reductions through an appropriate independent checking route remains
incomplete; the successful finite checks alone do not supply it.}

\section{Introduction and result}
A convex body is compact, convex and has nonempty interior. For a body
\(K=-K\subset\R^2\), write
\[
N_K(x)=\inf\{t>0:x\in tK\}.
\]
For independent \(u,v\), the polygon \(\conv\{\pm u,\pm v\}\) is a
parallelogram centered at the origin. Define
\begin{equation}\label{eq:W-definition}
W(K)=\inf\bigl\{2(N_K(u)+N_K(v)):
K\subseteq\conv\{\pm u,\pm v\},\ \det(u,v)\ne0\bigr\}.
\end{equation}
Equivalently, \(W\) minimizes the sum of the two Minkowski diagonal lengths
of a centered enclosing parallelogram. It is invariant under invertible
linear changes of coordinates.

Bezdek and Litvak's vertex index \(V(K)\) minimizes the sum of gauges over
arbitrary finite enclosing vertex sets \cite{BL}. Thus \(V(K)\le W(K)\),
but a lower bound for \(W\) need not be a lower bound for \(V\).
For the affine-regular hexagon
\(H=\conv\{\pm e_1,\pm e_2,\pm(e_1+e_2)\}\), their abstract and
Remark 2 after Theorem 4.1 assert equality \(V(H)=6\). That equality is
incorrect. Put
\[
a=\frac{1+\sqrt2}{2},\qquad b=\frac{2+\sqrt2}{4},\qquad
u=(a,0),\quad v=(b,2b).
\]
Since \(N_H(x,y)=\max\{|x|,|y|,|x-y|\}\) and \(2ab=a+b\),
the containment ratios of \(e_1,e_2,e_1+e_2\) in
\(\conv\{\pm u,\pm v\}\) are \(1/a,1,1\), while its total vertex
gauge is \(2(a+2b)=\Cstar<6\) \cite{Hvalue}.
The correct value is \(V(H)=W(H)=\Cstar\) \cite{Hvalue,Hclass}.
This is the sharp upper bound for both \(V\) and \(W\) over origin-symmetric
planar hexagons \cite{Hclass}. The bound \(W(K)\le\Cstar\), and hence
\(V(K)\le\Cstar\), also holds for all origin-symmetric bodies between
\(\conv\{\pm e_1,\pm e_2\}\) and \(H\), including every symmetric
octagon having an adjacent determinant-maximizing vertex pair
\cite{OneQuadrant}. These earlier results provide the benchmark and
motivation; none is needed to prove the lower bound below.

\begin{samepage}
\begin{theorem}\label{thm:main}
Let
\begin{equation}\label{eq:body}
\begin{gathered}
K=\conv\{\pm p_0,\pm p_1,\pm p_2,\pm p_3\},\\
(p_0,p_1,p_2,p_3)=((500,0),(491,480),(0,500),(-480,40)).
\end{gathered}
\end{equation}
Then \(K\) has eight genuine vertices and
\begin{equation}\label{eq:bounds}
\frac{11657}{2000}\le W(K)\le\frac{12859729099}{2206320000}.
\end{equation}
In particular \(W(K)>\Cstar\).
\end{theorem}
\end{samepage}
Put \(L=11657/2000\). The comparison with the benchmark is exact:
\begin{equation}\label{eq:target-gap}
L-3>0,\qquad (L-3)^2-8=\frac{1649}{4000000}>0.
\end{equation}
The enclosure interval in \eqref{eq:bounds} is approximately
\([5.8285,5.82858746646]\), whereas \(\Cstar\) is approximately
\(5.82842712475\). Its small width is not the point: the lower endpoint
excludes every centered quadrilateral below the hexagonal benchmark.
No exact value of \(W(K)\) is asserted.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.55, every node/.style={font=\small}]
  \draw[gray!55,thin] (-1.4,0)--(1.4,0);
  \draw[gray!55,thin] (0,-1.35)--(0,1.35);
  \filldraw[fill=gray!16,draw=black,line width=.8pt]
    (1,0)--(.982,.96)--(0,1)--(-.96,.08)--(-1,0)--(-.982,-.96)--(0,-1)--(.96,-.08)--cycle;
  \draw[densely dashed,line width=.8pt]
    (1.20295,1.176)--(-.848876,.875825)--(-1.20295,-1.176)--(.848876,-.875825)--cycle;
  \foreach \x/\y in {1/0,.982/.96,0/1,-.96/.08,-1/0,-.982/-.96,0/-1,.96/-.08}
    \fill (\x,\y) circle (1.1pt);
  \node[right] at (1.02,0) {$p_0$};
  \node[below left] at (.96,.93) {$p_1$};
  \node[above left] at (0,1) {$p_2$};
  \node[above left] at (-.96,.08) {$p_3$};
\end{tikzpicture}
\caption{The octagon and the rational enclosing quadrilateral used for the
upper bound, both divided by \(500\). The drawing is schematic; all
coordinates and the containment test in the proof are exact. Opposite
vertices of the octagon carry the opposite labels.}
\label{fig:octagon}
\end{figure}

The difficult part is completeness, not finding an inexpensive quadrilateral.
We first tighten arbitrary strip pairs using convexity of the norm sum.
A saddle-point argument then moves a minimizer to a gauge boundary or polar
vertex. It leaves only two facet normals, or one enclosing vertex pair on a
body-vertex ray. The latter families have rational contact switches and
explicit quadratic cost inequalities. The proof below includes the endpoint
where a whole polar face, rather than two boundary points, is available.
The intended reader is a convex-geometry or normed-plane specialist familiar
with gauges and polarity.

\section{Reducing the minimum to facets and vertex rays}\label{sec:reduction}

For an origin-symmetric polygon \(B\), let
\(B^\circ=\{a:a\cdot x\le1\text{ for all }x\in B\}\).
A centered quadrilateral is the intersection of two independent centered
strips. The following comparison is essential: containment alone does not
compare the gauges at the vertices of two different quadrilaterals.

\begin{lemma}[Tight-strip monotonicity]\label{lem:tight-strips}
For fixed independent strip directions, decreasing either strip halfwidth,
while retaining containment of \(B\), cannot increase the total vertex gauge.
Consequently the infimum defining \(W(B)\) can be taken over
\[
Q(a,b)=\{x:|a\cdot x|\le1,\ |b\cdot x|\le1\},
\qquad a,b\in\partial B^\circ,\quad \det(a,b)\ne0.
\]
\end{lemma}
\begin{proof}
In the basis dual to the strip directions, representatives of the two
antipodal vertex pairs are \(hr+ks\) and \(hr-ks\), where \(h,k>0\)
are the halfwidths. Their gauge sum
\[
F(h,k)=N_B(hr+ks)+N_B(hr-ks)
\]
is convex and even in each variable separately. An even convex function is
nondecreasing on the nonnegative half-line: a smaller nonnegative argument
is a convex combination of a larger argument and its negative. Reduce each
halfwidth to the support value of \(B\) in that direction. This preserves
containment and independence and does not increase \(2F\). Rescaling each
normal by its support value puts it on \(\partial B^\circ\).
\end{proof}

For \(D=\det(a,b)\), define
\begin{equation}\label{eq:strip-numerators}
U=(b_y-a_y,a_x-b_x),\qquad Z=(b_y+a_y,-a_x-b_x).
\end{equation}
Cramer's rule gives the vertices of \(Q(a,b)\) as
\(\pm U/D,\pm Z/D\), hence its cost is
\begin{equation}\label{eq:strip-cost}
f(a,b)=\frac{2\bigl(N_B(U)+N_B(Z)\bigr)}{|D|}.
\end{equation}

\begin{lemma}[Facet-or-ray reduction]\label{lem:facet-ray}
The minimum \(W(B)\) is attained. A minimizing quadrilateral can be chosen
so that either both strip normals are vertices of \(B^\circ\), or one
enclosing vertex lies on a ray through a vertex of \(B\).
\end{lemma}
\begin{proof}
A nonempty bounded-cost sublevel bounds both enclosing vertices, since
\(N_B\) is a norm. Containment persists under limits of their four-point
hulls. A dependent limiting pair cannot contain the full-dimensional body
\(B\), so the sublevel is compact and the minimum is attained. By
Lemma~\ref{lem:tight-strips} there is a minimizing tight-strip enclosure.

Choose edges of \(B^\circ\), parameterize their normals affinely by
\((t,s)\in[0,1]^2\), and partition this square at every change of the active
gauge functional of \(U\) or \(Z\). The partition consists of convex
polygonal cells. Actual gauge changes occur on vertex rays; taking affine
preimages of the full vertex lines gives a harmless refinement. On each open
part where \(D\ne0\), the numerator of \eqref{eq:strip-cost} is affine
and \(D\) is bilinear. Orient that part so that \(D>0\). At an interior
stationary point of \(f=N/D\),
\begin{equation}\label{eq:saddle}
\operatorname{Hess}f=-\frac{f}{D}\operatorname{Hess}D.
\end{equation}
If the mixed coefficient of \(D\) is nonzero, its Hessian has eigenvalues
of opposite signs, excluding a local minimum. If it is zero, both \(N\)
and \(D\) are affine; stationarity forces \(N=fD\) throughout the cell.
Since \(N=fD>0\), this constant-ratio cell cannot cross \(D=0\). The value
is constant and a minimizer can be moved to its boundary.

Such a move cannot lose a finite minimum at parallel normals. On the
compact set \(\partial B^\circ\times\partial B^\circ\), the numerator
in \eqref{eq:strip-cost} is uniformly positive: \(U=Z=0\) would imply
\(a=b=0\), impossible on the polar boundary. Thus the cost tends to
infinity as \(D\to0\). Constant cells, repeated gauge formulas and
lower-dimensional boundary cells cause no exception.

At a genuine gauge-change boundary, one of \(U,Z\), and therefore one
enclosing vertex, lies on a vertex ray of \(B\). Otherwise the boundary
fixes one normal at a polar vertex. With that normal fixed, the cost on
each fixed-gauge interval is affine divided by affine. It is monotone or
constant, so a minimum reaches a gauge change or a second polar vertex.
This proves the alternatives, including their common endpoints.
\end{proof}

Every actual vertex of an enclosure has gauge at least one. Indeed, a point
in the interior of \(B\) is in the interior of every body containing
\(B\), so it cannot be an extreme vertex of that enclosure. It follows that,
in searching for a cost below a number \(L<6\), an anchored vertex
\(u=\lambda p\), \(p\in\operatorname{vert}B\), satisfies
\begin{equation}\label{eq:ray-range}
1\le\lambda<L/2-1<2.
\end{equation}
The closed interval \([1,2]\) is therefore sufficient for the lower-bound
test below. This restriction is used only for thresholds at most six.

\begin{lemma}[The polar-face endpoint]\label{lem:ray-endpoint}
Suppose a tight-strip enclosure has an enclosing vertex \(u=p\), where
\(p\) is a vertex of \(B\). Its two normals can be replaced by the
endpoints of the polar face \(\{a\in B^\circ:a\cdot p=1\}\)
without increasing cost or moving the pair \(\pm p\).
\end{lemma}
\begin{proof}
Flip either normal if necessary so that both have value one at \(p\).
Their line can be an entire polar face; tangency alone does not select
its endpoints. Replacing them by those endpoints enlarges their symmetric
polar hull and hence produces a smaller primal quadrilateral \(Q'\subseteq Q\)
with the same pair \(\pm p\). Write its other vertex as
\(w=\xi p+\eta v\), where \(\pm v\) is the other old pair and
\(|\xi|+|\eta|\le1\). Since \(N_B(p)=1\le N_B(v)\),
\[
N_B(w)\le |\xi|+|\eta|N_B(v)\le N_B(v).
\]
The endpoints are distinct and independent because \(p\) is a genuine
polygon vertex, so \(Q'\) is nondegenerate.
\end{proof}

\section{The octagon and its polar}\label{sec:octagon}

Write the four generators in \eqref{eq:body} as
\[
p_0=(500,0),\quad p_1=(491,480),\quad
p_2=(0,500),\quad p_3=(-480,40).
\]
In the cyclic list \(p_0,p_1,p_2,p_3,-p_0,-p_1,-p_2,-p_3\), the
consecutive turn determinants are
\(235500,235460,10000,9960\), repeated twice. All are positive.
The supporting functionals on the first four edges are
\begin{equation}\label{eq:polar-list}
\begin{aligned}
g_0&=(1/500,3/80000),&\qquad g_1&=(1/12275,1/500),\\
g_2&=(-23/12000,1/500),&\qquad g_3&=(-1/500,1/1000).
\end{aligned}
\end{equation}
with \(g_{i+4}=-g_i\). Each equals one on its two incident generators
and is at most one on the other six. Thus \(K\) has eight genuine
vertices with strictly positive turns, and
\begin{equation}\label{eq:octagon-gauge}
N_K(x)=\max_{0\le i<8}g_i\cdot x.
\end{equation}

For completeness, the six absolute determinants of distinct pairs among
\(p_0,\ldots,p_3\) are
\(240000,250000,20000,245500,250040,240000\), in lexicographic pair order.
The maximum is \(\det(p_1,p_3)=250040\); no adjacent pair attains it.
In the basis \((p_1,p_3)\), the body has alternating form
\begin{equation}\label{eq:alternating-normalization}
\begin{gathered}
\conv\{\pm e_1,\pm(a,b),\pm e_2,\pm(-c,d)\},\\
(a,b,c,d)=\left(\frac{6000}{6251},\frac{12275}{12502},
                    \frac{500}{6251},\frac{6000}{6251}\right),
\qquad ad+bc=\frac{6250}{6251}<1.
\end{gathered}
\end{equation}
In particular the displayed original axes, whose determinant is \(250000\),
must not be mistaken for a maximal pair. Invertible linear maps preserve
the objective because \(N_{TK}(Tx)=N_K(x)\).

\section{An explicit lower certificate}\label{sec:certificate}

Put \(L=11657/2000\). We apply Lemma~\ref{lem:facet-ray} and exclude
both alternatives below cost \(L\).

\subsection{Two facet normals}
Changing the sign of either strip normal does not change its strip.
It therefore suffices to use the six unordered pairs among
\(g_0,g_1,g_2,g_3\). Substitution in \eqref{eq:strip-numerators} and
\eqref{eq:octagon-gauge} gives Table~\ref{tab:facet-pairs}.
These six cases represent all 24 unordered nonparallel signed-normal pairs;
the other four pairs of polar vertices are opposite and hence parallel.
The smallest listed cost is \(715969/120240>L\).

\begin{table}[htbp]
\centering
\begin{tabular}{cccccc}
\toprule
Pair & Cost & Pair & Cost & Pair & Cost\\
\midrule
\((0,1)\)&\(5686999/942000\)&\((0,2)\)&\(11455504/1919319\)&\((0,3)\)&\(398826/40753\)\\
\((1,2)\)&\(5686999/941840\)&\((1,3)\)&\(715969/120240\)&\((2,3)\)&\(119738/12275\)\\
\bottomrule
\end{tabular}
\caption{Exact costs for the two-facet-normal alternative.}\label{tab:facet-pairs}
\end{table}

\subsection{Four vertex rays}
For the ray through \(p_i\), choose as partner respectively
\(p_2,p_3,p_0,p_1\). In this basis the upper-half-plane vertices are
\((r,s),(0,1),(-t,w)\), with the parameters in Table~\ref{tab:ray-data}.
The anchored vertex is \(u=(\lambda,0)\). An anchor on the opposite ray
is handled by its antipodal vertex. Flip either strip normal as necessary
so that both have value one at \(u\).

\begin{table}[htbp]
\centering\small
\begin{tabular}{c@{\quad}cccccc}
\toprule
Ray & \(r\)&\(s\)&\(t\)&\(w\)&\(\theta=t/(1-w)\)&\(\gamma=(1-s)/r\)\\
\midrule
0&\(491/500\)&\(24/25\)&\(24/25\)&\(2/25\)&\(24/23\)&\(20/491\)\\
1&\(6000/6251\)&\(12275/12502\)&\(500/6251\)&\(6000/6251\)&\(500/251\)&\(227/12000\)\\
2&\(24/25\)&\(491/500\)&\(2/25\)&\(24/25\)&\(2\)&\(3/160\)\\
3&\(12275/12502\)&\(6000/6251\)&\(6000/6251\)&\(500/6251\)&\(2000/1917\)&\(502/12275\)\\
\bottomrule
\end{tabular}
\caption{The four anchored coordinate systems. Rays 2 and 3 have negative basis
orientation, with determinants \(-250000\) and \(-250040\), respectively;
this does not alter containment or the gauge.}\label{tab:ray-data}
\end{table}

The upper supporting lines through the pair \(\pm u\) have equations
\begin{equation}\label{eq:ray-supports}
\frac{x}{\lambda}+\alpha y=1,\qquad
-\frac{x}{\lambda}+\beta y=1,
\end{equation}
where
\begin{equation}\label{eq:ray-alpha-beta}
\alpha=\min_{y_j>0}\frac{1-x_j/\lambda}{y_j},\qquad
\beta=\min_{y_j>0}\frac{1+x_j/\lambda}{y_j}.
\end{equation}
For \(\lambda>1\), the line \(a\cdot u=1\) cuts the polar interior,
so its only boundary points are these two endpoints; they are the normals
of any tight enclosure with this anchored vertex. At \(\lambda=1\),
Lemma~\ref{lem:ray-endpoint} supplies the same endpoint family without
increasing cost. Their other intersection is
\begin{equation}\label{eq:ray-other-vertex}
v=\left(\frac{\lambda(\beta-\alpha)}{\alpha+\beta},
                         \frac2{\alpha+\beta}\right).
\end{equation}

Here all four data rows satisfy \(0<r,s,t,w<1\),
\(1<\theta\le2\), and \(r>2(1-s)\). On \(1\le\lambda\le2\),
the three comparisons in each minimum of \eqref{eq:ray-alpha-beta} reduce to
\begin{equation}\label{eq:ray-contact-choice}
\alpha=\frac{\lambda-r}{s\lambda},\qquad
\beta=\begin{cases}
(\lambda-t)/(w\lambda),&1\le\lambda\le\theta,\\
1,&\theta\le\lambda\le2.
\end{cases}
\end{equation}
Indeed \((1+t/\lambda)/w>1\),
\((1-r/\lambda)/s\le1\), and
\((1+r/\lambda)/s>1\); the remaining comparison is precisely
\(\lambda\le\theta\). Both coefficients in
\eqref{eq:ray-contact-choice} are positive, so all denominators are positive.

In each row, gauge notation refers to the image of \(K\) in that row's
basis; affine invariance preserves the cost. The gauge at \(v\) is especially simple:
\begin{equation}\label{eq:ray-active-gauge}
N_K(v)=\gamma v_x+v_y
\end{equation}
in the corresponding basis. To verify the active cone, put
\(\xi=v_x/v_y=\lambda(\beta-\alpha)/2\). Before the contact switch,
\[
\xi=\frac{\lambda(s-w)+rw-st}{2sw};
\]
it is increasing because \(s>w\), and its value at one is positive
for each data row. After the switch,
\(\xi=(r-(1-s)\lambda)/(2s)\), which lies in \([0,r/s]\).
The formulas agree at \(\theta\), so \(0\le\xi\le r/s\) throughout.
This is exactly the cone between \((0,1)\) and \((r,s)\), whose edge
functional is \((\gamma,1)\). Thus \eqref{eq:ray-active-gauge} follows
from the polar description, including ties at endpoints.

For a compact way to check the remaining arithmetic, write the half-cost
as \(\lambda(A\lambda+B)/(C\lambda+D)\). Before the switch the
coefficients, without any scaling requirement, are
\begin{equation}\label{eq:ray-first-cost}
\begin{aligned}
A&=s+w+\gamma(s-w),& B&=\gamma(rw-st)+2sw-rw-st,\\
C&=s+w,&D&=-rw-st.
\end{aligned}
\end{equation}
After the switch they are
\begin{equation}\label{eq:ray-second-cost}
A=1+s-\frac{(1-s)^2}{r},\quad B=1+s-r,\quad
C=1+s,\quad D=-r.
\end{equation}
The positive denominator follows also directly from
\eqref{eq:ray-contact-choice}. Hence cost minus \(L\) has the sign of
\begin{equation}\label{eq:ray-threshold-polynomial}
2A\lambda^2+(2B-LC)\lambda-LD.
\end{equation}
Substituting Table~\ref{tab:ray-data} gives the integer polynomials in
Table~\ref{tab:quadratics}, each a positive multiple of
\eqref{eq:ray-threshold-polynomial}. The extra cuts \(6251/5500\) on ray 0 and \(25/22\) on ray 3 arise
from ties between inactive support candidates retained by the checker.
At these cuts the two nonselected candidates for \(\beta\) are equal
and exceed one; the selected value remains \(\beta=1\). Neither cut
changes the contacts or cost formula, so the nine-row table is a harmless
refinement of the seven essential intervals.

\begin{table}[htbp]
\centering\small
\begin{tabular}{ccrrr}
\toprule
Ray&Interval&\(a\)&\(b\)&\(c\)\\
\midrule
0&\([1,24/23]\)&13206000000&-48016359500&35778142337\\
0&\([24/23,6251/5500]\)&1923120000&-4648719260&2810281217\\
0&\([6251/5500,2]\)&1923120000&-4648719260&2810281217\\
1&\([1,500/251]\)&11654497&-28550341&17485500\\
1&\([500/251,2]\)&297272471&-713152467&419652000\\
2&\([1,2]\)&13874375&-33988475&20819402\\
3&\([1,2000/1917]\)&52831040&-192065262&143089675\\
3&\([2000/1917,25/22]\)&48081607360&-116225500674&70257030425\\
3&\([25/22,2]\)&48081607360&-116225500674&70257030425\\
\bottomrule
\end{tabular}
\caption{Positive multiples \(a\lambda^2+b\lambda+c\) of the lower-bound
polynomials. The intervals cover \([1,2]\) on every ray.}\label{tab:quadratics}
\end{table}

Here is one complete substitution. On ray 1 before its switch,
\eqref{eq:ray-first-cost} simplifies to
\[
\frac{\text{cost}}2=
\frac{\lambda(11654497\lambda+5406500)}{11652000\lambda-6000000}.
\]
The numerator of cost minus \(L\) is twice
\[
P(\lambda)=11654497\lambda^2-28550341\lambda+17485500.
\]
Its leading coefficient is positive and
\(4\cdot11654497\cdot17485500-28550341^2=16857957719>0\).
Thus this row is positive even on the whole real line.

The same test proves positivity of rows 2, 3, 6, 8 and 9: their distinct
positive values of \(4ac-b^2\) are, respectively,
\(7441297853212400\), \(208329669375\), and
\(3916797775721257724\), with repetitions as in the table.
Rows 1 and 7 decrease on their intervals, and their right-endpoint values are
\[
\frac{28262852273}{529}>0,\qquad
\frac{784618163075}{3674889}>0.
\]
Row 5 increases on its interval and has left-endpoint value
\(11255978793500/63001>0\). These monotonicity statements follow by
substituting the relevant endpoint into \(2a\lambda+b\): for rows 1 and 7
the derivative is still negative at the right endpoint, and for row 5 it
is already positive at the left endpoint.

Every ray candidate therefore has cost at least \(L\), as does every
two-facet candidate. Lemma~\ref{lem:facet-ray} proves
\begin{equation}\label{eq:proved-lower}
W(K)\ge\frac{11657}{2000}>\Cstar,
\end{equation}
where the strict final comparison is the exact calculation
\[
\left(\frac{11657}{2000}-3\right)^2-8
=\frac{1649}{4000000}>0,
\qquad \frac{11657}{2000}>3.
\]

\subsection{Alternative two-normal certificate}\label{sec:alternative}
The support gives a second route using only Lemma~\ref{lem:tight-strips}.
For each of the 64 ordered pairs of polar edges, parameterize its normals
over a unit square and divide it by the vertex-line preimages for \(U,Z\).
On every resulting convex polygonal cell,
\(S=N_K(U)+N_K(Z)\) is affine and \(D\) is bilinear. The required bound is
equivalent, for \(D\ne0\), to both undivided inequalities
\[
2S-LD\ge0,\qquad 2S+LD\ge0.
\]
Their Hessians have opposite-sign eigenvalues when the mixed coefficient is
nonzero; otherwise the functions are affine. Thus each minimum reaches a
cell boundary. The tests are meaningful also at \(D=0\), where \(S>0\).
Split every arrangement line at its exact intersections. On each resulting
segment, fixed active gauge functionals make either expression a quadratic
in one variable. The exact checker tests its endpoints and, when convex
with its vertex in the segment, its vertex. The full finite list has
672 segments and 1,344 sign tests, all positive at \(L=11657/2000\).
The report supplies the implementation, independent checks and controls.
This route bypasses Lemmas~\ref{lem:facet-ray} and~\ref{lem:ray-endpoint}.

\section{A rational upper enclosure}\label{sec:upper}

Take
\begin{equation}\label{eq:upper-vertices}
u=(24059/40,588),\qquad
v=(-156070733/367720,4025644/9193).
\end{equation}
Their determinant is \(4715564000/9193>0\). A point \(x\) belongs to
\(\conv\{\pm u,\pm v\}\) exactly when
\[
\frac{|\det(x,v)|+|\det(u,x)|}{|\det(u,v)|}\le1.
\]
For \(p_0,p_1,p_2,p_3\) the left side is respectively
\(1,40/49,1,95433/98000\); the negatives repeat these values.
Thus the quadrilateral contains \(K\). Equation~\eqref{eq:octagon-gauge}
gives
\[
N_K(u)=\frac{49}{40},\qquad
N_K(v)=\frac{7454245099}{4412640000}.
\]
The first maximum is attained by \(g_0,g_1\), the second by \(g_2\).
Consequently
\begin{equation}\label{eq:proved-upper}
W(K)\le2\bigl(N_K(u)+N_K(v)\bigr)
=\frac{12859729099}{2206320000}.
\end{equation}
Together, \eqref{eq:proved-lower} and \eqref{eq:proved-upper} prove
Theorem~\ref{thm:main}. They give a certified interval, not an exact value
of \(W(K)\).

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The theorem concerns origin-centered quadrilaterals measured in the gauge of
the specific octagon \eqref{eq:body}; invertible linear images give the same
value. It disproves a universal upper bound \(W\le\Cstar\), not an
identified published theorem asserting that bound. It does not establish
\(V(K)>\Cstar\), determine the exact \(W(K)\), or identify the largest
possible \(W\) over symmetric planar bodies. The unrestricted vertex-index
bound and a sharp centered bound remain separate questions. The generic
strip reduction is reusable for rational symmetric polygons; its finite
arithmetic does not replace its geometric completeness argument.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
v2.6 Accepted \cite{AIMR}. Theorem~\ref{thm:main} has candidate status under
that protocol. Its evidence is the continuous reduction, the displayed
rational inequalities and the directly checked upper enclosure. The
accompanying Public Research Assurance Record maps those components to exact
sources and independent implementation checks. The general reductions still
lack the completed independent verification needed for established status;
no proof-assistant formalization or qualified human proof examination is
claimed. The protocol is not external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with discovery, proof development,
programming and exposition. ChatGPT (OpenAI) provided adversarial AI component
review and independently implemented exact checks; the report records the
actual coverage and context. Claude (Anthropic) provided adversarial manuscript
review and a fresh-context specialist-exposition audit. Robert Barritz directed
the investigation and
retains responsibility for release and corrections. No qualified human
mathematical examination is documented. The report identifies the reviewed
edition, context limits and the checked clarification successor; the AI audit
is not human examination.

\paragraph{Tool and Computational Resource Disclosure.}
Numerical optimization was used to locate the example, but no floating-point
search is a premise of the proof. Reproduction uses Python's standard-library
rational arithmetic and JavaScript BigInt rational arithmetic. The exact
checks require no solver, accelerator, network connection or external AI
service. The report gives actual versions, measured runs and retained limits.

\paragraph{Reproducibility and supporting material.}
The accompanying archive is
\begin{quote}\small\nolinkurl{PLANAR_OCTAGON_W_SUPPORT_V1_20261031.zip}.\end{quote}
Its \texttt{README.txt} gives inspection, integrity and exact-replay routes.
The subordinate Verification and Reproducibility Report is
\begin{quote}\small\nolinkurl{report/PLANAR_OCTAGON_W_VERIFICATION_REPORT_V1_20261031.pdf}.\end{quote}
The support contains the article sources, explicit arithmetic records,
independent checkers, the Public Research Assurance Record, and the actual
GPT and Claude review reports. A complete alternative certificate covers all
ordered pairs of polar edges without using the facet-or-ray reduction, as
explained in Section~\ref{sec:alternative}.

\paragraph{Reuse and corrections.}
Original text, code and data are offered under CC0 1.0 Universal; cited works
and software retain their own rights. Reports may be submitted at
\url{https://tally.so/r/XxVr7O}, identifying this edition and the affected
statement. Released editions will be preserved, with substantive corrections
linked to the versions they affect under the response process recorded in
the support.

\end{document}